\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.92in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Four alternating FK arms from convergence of a single chordal interface},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, alternating arms, Schramm-Loewner evolution, double points, Hausdorff dimension}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathbb D}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}

\newcommand{\arm}{\pi_4}
\newcommand{\hd}{\dim_{\mathrm H}}
\newcommand{\sle}{\mathrm{SLE}_{\kappa}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Four alternating FK arms from convergence\\of a single chordal interface}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 15, 2026\\[4pt]\small\DOI{10.5281/zenodo.25266655}}
\begin{document}
\maketitle

\begin{abstract}
For the critical square-lattice random-cluster model with fixed $1<q<4$, assume convergence of the ordered Dobrushin interface in one marked disc to chordal $\sle$, where $\kappa=4\pi/\arccos(-\sqrt q/2)$. We prove that the alternating four-arm exponent is $(12-\kappa)(4+\kappa)/(8\kappa)$, uniformly in the inner radius. At $q=3$ this gives $33/20$. Under the same hypothesis the exponent also governs four traversals of an annulus by the limiting curve. The proof relates the extreme limiting arm exponents to the Hausdorff dimensions of interior double points of subsequential interface limits. Choosing the outer radius at a maximum or minimum of a weighted arm probability gives simultaneous control of the scales needed for an energy estimate or a covering argument.
\end{abstract}

\section{The four-arm probability}

Four alternating arms from a small square can force one exploration path to visit the square twice, with a macroscopic excursion in between. In the scaling limit the two visits can become a double point. The difficulty in reading an exponent from this picture is that Hausdorff dimension alone gives no upper estimate for the probability of two near visits to a prescribed point. We instead mark many possible centres on the \emph{same} discrete interface and construct a measure on the double points of a limiting curve.

Fix $1<q<4$ and $p=\sqrt q/(1+\sqrt q)$. For integers $r<R$ let $\arm(r,R)$ be the infinite-volume FK probability on $\Z^2$ of four disjoint arms across the square annulus between $\Lambda_r$ and $\Lambda_R$, where $\Lambda_s=[-s,s]^2$. The arms alternate in cyclic order between open primal paths and open dual paths. A dual edge is open when its primal edge is closed. We use the corresponding dual rims and the admissible microscopic cutoff $r_\sigma$ of \cite[\S6]{dmt} for $\sigma=1010$. All connections in arm events use actual edges.

\paragraph{The marked disc.}
Take the unit disc $\D$ with marks $1,-1$. Use the usual inner square-lattice approximations at mesh $1/N$, with simple nearest-neighbour polygonal boundaries and counterclockwise parametrizations tracking the circle within $O(1/N)$, with corresponding marks at parameters $0,1/2$. The counterclockwise arc from the first mark to the second is free, with random boundary edges. Wire the complementary arc, including the endpoints, and draw its boundary edges open. Write $\eta_N$ for the medial interface from the first mark to the second. At each edge midpoint pair the medial half-edges around the dual faces if the primal edge is open and around the primal endpoints otherwise. Retain the order at repeated visits.

For curves on $[0,1]$ take the infimum of uniform distance over increasing homeomorphic reparametrizations, identifying curves at distance zero. Our convergence hypothesis in this metric is
\begin{equation}\label{eq:H}\tag{H}
 \eta_N\ \Longrightarrow\ \eta
 \qquad\eta\sim\text{chordal }\sle\text{ in }\D\text{ from }1\text{ to }-1,\qquad
 \kappa=\frac{4\pi}{\arccos(-\sqrt q/2)}.
\end{equation}
The OpenAI Math Release preprint \cite[Theorem 1.1(i), (1.3)--(1.4)]{oai} states convergence in deterministic Jordan domains. We take only the above instance as a hypothesis. We do not verify the proof of that preprint.

\begin{theorem}\label{thm:main}
Assume \eqref{eq:H}. Put $a=(12-\kappa)(4+\kappa)/(8\kappa)$. Then
\begin{equation}\label{eq:main}
 \arm(r,R)=(r/R)^{a+o(1)}
 \qquad (R/r\to\infty)
\end{equation}
uniformly over integers $r\ge r_\sigma$. Fix $0<\rho<1/128$. The probability that $\eta$ has four closed time intervals with disjoint interiors, each visiting both $\{|z|<h\}$ and $\{|z|>\rho\}$ in either order, is $h^{a+o(1)}$ as $h\downarrow0$.
\end{theorem}

At $q=3$ we have $\kappa=24/5$ and $a=33/20$. At $q=2$ we recover $35/24$. Wu \cite[p.~5]{wu} discusses the relation of the predicted four-arm exponent to the dimension of double points. Miller and Wu \cite{mw} computed this dimension. A two-interface argument for the FK-Ising exponent appears in \cite{ising}. An earlier lower bound for alternating arm probabilities \cite[Proposition 6.3]{mix} already uses a single marked disc, together with a lower estimate of Wu. Our proof of both bounds uses neither a multiple-interface scaling limit nor an SLE arm probability estimate.

The attachment construction of \cite[\S2]{attach} turns alternating arms into repeated visits. We use its simultaneous arm and visit witnesses to bound correlations between centres. The other direction uses the geometry of all medial arcs in a common annulus. These steps let us formulate the relation with dimension before identifying any limiting curve.

\section{A criterion in terms of subsequential limits}

Let $E(\gamma)$ consist of interior points $z$ visited twice by $\gamma$ with a nonconstant excursion in between. Equivalently there are $t_1<t_2<t_3$ with $\gamma(t_1)=\gamma(t_3)=z$ and $\gamma(t_2)\ne z$. This convention excludes pauses. For a subsequential law $P$ of the interfaces write
\[
 d(P)=\mathop{\rm ess\,sup}_{\gamma\sim P}\hd E(\gamma).
\]
The dimension is that of a spatial set. The essential supremum allows the dimension to be random. For admissible radii set
\[
 e(r,R)=\frac{-\log\arm(r,R)}{\log(R/r)},\qquad
 e_-=\lim_{M\to\infty}\inf_{R/r\ge M} e(r,R),\qquad
 e_+=\lim_{M\to\infty}\sup_{R/r\ge M} e(r,R).
\]
By \cite[Proposition 6.8]{dmt}, $\arm(r,R)\ge c(r/R)^{2-c}$ for some $c>0$, so $0\le e_-\le e_+<2$.

\begin{theorem}\label{thm:criterion}
Suppose every sequence of the disc approximations with $N\to\infty$ admits a further subsequence along which the ordered interfaces converge in law. Let $\mathcal L$ be the set of all such limit laws. Then
\begin{equation}\label{eq:criterion}
 \sup_{P\in\mathcal L}d(P)=2-e_-,
 \qquad
 \inf_{P\in\mathcal L}d(P)=2-e_+ .
\end{equation}
In particular the uniform logarithmic exponent exists if and only if all $d(P)$ agree. In that case the exponent is $2-d(P)$.
\end{theorem}

The two directions use the familiar covering and second-moment methods for random sets, as in \cite[Proposition 1]{bef}. The two-centre estimate has a counterpart for percolation pivotals in \cite[Lemma 4.5]{gps}. If arms are scarce, a first moment bound gives economical covers of $E(\gamma)$. If arms are abundant, the cost of two nearby marks is controlled by a single common outer arm event. A finite-energy measure then gives a lower bound on dimension with positive probability. A large or small value of $e(r,R)$ on just one annulus need not control the intermediate scales. Section~\ref{sec:records} makes a choice of outer radius that supplies all those bounds at once.

\section{Two comparisons in the bulk}

Throughout, constants may depend on $q$ and the fixed geometry. We use two estimates of Duminil-Copin, Manolescu and Tassion \cite{dmt}. First, the probability of an event supported in $\Lambda_t$ is comparable with its plane probability under arbitrary exterior data on $\Lambda_{2t}$, by (2.4) there and the spatial Markov property. This applies also to translated boxes and to events of mixed colours. Second, Proposition 6.3 gives
\begin{equation}\label{eq:qm}
 \arm(r,R)\asymp\arm(r,s)\arm(s,R),\qquad r_\sigma\le r\le s\le R ,
\end{equation}
with the equal-radius factor taken as one. Fixed ratios have uniformly positive probabilities. For large radii one can force four crossings in disjoint strips of alternating colours by conditioning on the exterior of each strip and applying the uniform quad bound \cite[Theorem 1.2]{dmt} and duality. Finitely many smaller admissible scales are covered by finite energy. Hence bounded changes of scale cost bounded factors in \eqref{eq:qm}.

\subsection{Arms and repeated visits in the same sample}

Set $L=1/64$, $R=\lfloor LN\rfloor$ and $K=[-1/8,1/8]^2$. For a lattice point $x$ with $x/N\in K$ let $G_x$ require both of the following.
\begin{enumerate}
\item Four alternating arms about $x$ cross the square annulus from $r$ to $\lfloor9R/16\rfloor$ in lattice units.
\item The strand $\eta_N$ visits $\overline B(x/N,2r/N)$ twice, reaching distance at least $R/(2N)$ from $x/N$ between visits.
\end{enumerate}

\begin{lemma}\label{lem:joint}
There is a fixed $r_0$ such that for all sufficiently large $N$ and $r_0\le r\le R/32$, writing $p_*=\arm(r,R)$, we have
\begin{align}
 c p_* &\le \PP(G_x)\le C p_*,\label{eq:one}\\
 \PP(G_x\cap G_y)&\le C p_*^2/\arm(s,R),\qquad
 s=\min\{R,\max\{r,\|x-y\|_\infty\}\}.\label{eq:two}
\end{align}
\end{lemma}

\begin{proof}
For the upper bound in \eqref{eq:one}, keep only the arms and use bulk comparison. For the lower bound use the joined-arm event in \cite[Lemma 3 and proof of Theorem 1]{attach}. In the centred construction the arms in item 1 occur with both primal arms connected by open paths to the wired arc and both dual arms connected by dual-open paths to the free arc on the dual side. The probability is at least $c p_*$. The construction uses the localization in \cite[Proposition 6.5]{dmt} and the simultaneous separation estimate in \cite[Lemma D.3]{li}.

On this event the strand, rounded into a simple crosscut, has a passage across each of the four sectors between the arms. Indeed the arms bounding a sector lie on opposite sides of the strand. Crossings of the inner sector edge that return to that edge pair off, and the strand cannot leave across either arm. The margins $\sqrt2 r+O(1)<2r$ and $9R/16-O(1)>R/2$ absorb the rounding. The inner witnesses of the first and last passages bracket an outer witness of an intervening passage. Thus the same configuration supplies item 2.

We detail the uniformity under translation since we need many centres under one fixed interface law. Translate the plane construction of \cite[\S2]{attach} by the integer vector $x$, including the rectangle used for separation, the bins for landing positions and the inner circuit. The local witness event before the extensions to the boundary is supported in $x+\Lambda_{3R+O(1)}$, whose double fits inside the disc. The same bulk comparison applies.

Only the routes of the two outgoing strips to the fixed boundary arcs change. For fixed separation parameter there are finitely many choices of exit positions and widths in the normalized construction, up to vanishing rounding errors. Join one exit to the interior of its assigned boundary arc by a simple polygonal path. Cutting the remaining annular region along that path leaves room to join the other exit to its own boundary arc. Thicken the paths disjointly, with transverse overlaps at the original strips. They end in transverse rectangles at compact subarcs of the circle. The terminal quads have bounded extremal distances, as seen by using parallel lattice columns transverse to the boundary stopped at first contact, with dual columns at the dual terminal. These margins persist on a neighbourhood of each limiting centre by shifting the initial pieces while leaving slack at the joins. Compactness of $K$ gives a common bound on the number and shapes of the required quads. The two extensions still use disjoint edge sets and preserve the separate conditional monotonicities in \cite[Lemma 3]{attach}. The positive lower bound is uniform in the centre.

For \eqref{eq:two} put $d=\|x-y\|_\infty$. When $d<128r$ use \eqref{eq:one} and \eqref{eq:qm}. Bounded $R/r$ is also immediate. Otherwise set $u=\lfloor\min(d,R)/16\rfloor$. Keep just the arms from $2r$ to $u$ at both centres. If $d\le R/32$, keep also the arms about $x$ from $4d$ to $\lfloor R/2\rfloor$. Each restriction is concentric with its own witnesses. Taking last inner exits before first outer hits preserves the cyclic order.

The small events depend on boxes of radius $u+O(1)$. Their triple boxes are disjoint and avoid the retained outer event. Condition outside one triple box and use bulk comparison to bound its small event by $C\arm(2r,u)$, then repeat for the other box. We have dropped the strand and boundary connection conditions before conditioning. When $d\le R/32$ this gives
\[
 C\arm(r,d)^2\arm(d,R)\ \le\ C'\frac{p_*^2}{\arm(d,R)}
\]
by \eqref{eq:qm}. For $d>R/32$ the two small events alone cost at most $Cp_*^2$. This also proves the stated bound.
\end{proof}

\subsection{From traversals to actual paths}

For one strand a cropping argument appears in \cite[Lemma 6.1]{mix}. We give the form needed for several strands, following the territorial counting in \cite[Lemma 12.3]{oai}. In particular we keep track of the cyclic order after changing the shapes of the rims.

\begin{lemma}\label{lem:crop}
In a bulk annulus about $z$, suppose there are four traversals in total among the medial curves between distances strictly below $s$ and strictly above $S$, in either direction. Require disjoint interval interiors on any one curve. Suppose $S\ge32s$ and $s$ exceeds a sufficiently large constant times the mesh. Then there are four actual alternating arms in the square annulus of radii $4s,S/4$ about the nearest lattice vertex, up to lattice rounding.
\end{lemma}

\begin{proof}
Resolve every medial switch into two disjoint arcs, preserving traversal order and moving the drawing by at most a bounded number of mesh lengths. Cut the entire family at generic circles about the rounded centre with radii in $(3s/2,2s)$ and $(3S/4,7S/8)$. Each traversal gives a distinct component joining the two circles. All such components are disjoint simple arcs. They cut the annulus into sectors.

Colour the two sides of each arc by the adjacent primal and dual regions. The colour flips at each transverse crossing of the inner cutting circle. Between successive through arcs the other intersections of that circle come in pairs, since a returning arc must have both endpoints in the same sector. Hence the two banks facing into each sector have matching colours on the inner circle. The colour is constant along a given bank, and the sectors alternate.

To see how a bank gives a lattice walk, use the tile with corners at the endpoints of a primal edge and the two incident face centres. An open edge joins the primal corners by its diagonal. The two switch arcs cut off the dual corners separately. For a closed edge interchange primal and dual. On a given side of a traversal, successive adjacent corners either coincide or are joined by the open diagonal of the appropriate colour. These local connections and short paths from the bank to the corners miss all resolved arcs. At a corner use the connected neighbourhood formed by the incident tiles.

Choose one such bank for each sector. Follow it from circle to circle, staying just inside the sector. In the middle replace the track by the actual walk just described. More precisely, splice at every passage through auxiliary circles of radii $5s/2$ and $S/2$, perturbed by at most one mesh for transversality. Use short corner connections there. The tiles in the middle have clearance from both cutting circles, so the walk stays in the chosen sector. All nonlattice pieces lie strictly inside the inner square or strictly outside the outer one, since $5s/2<4s$ and $S/2>\sqrt2 S/4$.

Take a simple path through each finite polygonal network so obtained. No new edges are needed between the squares, since lattice segments of one colour can meet only at vertices or along shared edges. Different sectors give disjoint paths. Up to first hit of the outer square, the paths from the inner circle have the cyclic order of their starting points. Taking the last inner-square exits before these hits preserves the order.

For clarity, suppose the primal levels in lattice units are the integers $u,v$. For dual inner level $u-1/2$ or $u+1/2$ use a common transverse square cut at $u+1/4$ or $u+3/4$, respectively. For dual outer level $v-1/2$ or $v+1/2$ cut at $v-3/4$ or $v-1/4$, respectively. Keep the inward endpoint of the departure edge and the outward endpoint of the arrival edge. Both edges already belong to the disjoint paths. The transverse cuts see the cyclic order for both colours. Selecting four consecutive sectors proves the claim.
\end{proof}

\section{Two tests for dimension}

Fix a subsequence along which the ordered curves converge in law to $P$. We write $N$ for its index in the original sequence.

\subsection{Covers from scarce arms}

For $m\ge2$ restrict $E(\gamma)$ to points of $K_m=\{|z|\le 1-1/m\}$ admitting a return with intervening displacement at least $1/m$ from the point. These sets are compact, with closed incidence in curve and point. Indeed, align representatives by increasing homeomorphisms to a fixed representative of the limiting curve and pass to a subsequence of the three witness times. The same argument at zero curve distance shows independence of the representative. Dimension is measurable since containment of each compact fibre in a finite union of rational open balls is open in the curve, and finite covers by such balls suffice to test dimension. The union over $m$ exhausts $E(\gamma)$.

For small dyadic $h$ cover $K_m$ by grid squares of side $h$. If one of them contains a point of this restricted set, the curve makes four traversals about the square's centre between radii strictly below $3h$ and strictly above $S_m=1/(10m)$. The two endpoints of the curve are outside, as is a point between the two visits. Strict traversal is an open event in the ordered metric by retaining its witnesses. Its probability under $P$ is at most the lower limit of the discrete probabilities. By Lemma~\ref{lem:crop}, for all large $N$ the latter are at most
\begin{equation}\label{eq:cover}
 C_m\arm(\lceil hN\rceil,N).
\end{equation}
Indeed the cropped annulus has radii $12hN+O(1)$ and $S_m N/4+O(1)$ with a bulk buffer. Bulk comparison applies there and \eqref{eq:qm} absorbs the two changes of scale.

Suppose for some $0\le b<2$ and each sufficiently small fixed dyadic $h$ that
\[
 \liminf_N\arm(\lceil hN\rceil,N)\le C h^b.
\]
For $t>2-b$ the expected sum of the $t$-powers of the diameters of the marked squares is $O_m(h^{b+t-2})$. This is summable over dyadic scales. The covers therefore have vanishing cost almost surely. Taking a countable exhaustion in $m,t$ gives $d(P)\le 2-b$. In particular,
\begin{equation}\label{eq:upper}
 d(P)\le2-e_-
\end{equation}
by applying the test for every $0<b<e_-$, with the case $e_-=0$ immediate.

\subsection{A measure from abundant arms}

Now take $R=\lfloor N/64\rfloor$ and allow $r\ge r_0$ to vary with $N$, with $h=r/N\to0$. Suppose for some $0\le b<2$ we have
\begin{equation}\label{eq:abundant}
 \arm(s,R)\ge c(s/R)^b \quad \text{for all integers }r\le s\le R
\end{equation}
with $c$ independent of $N$. We show $d(P)\ge2-b$.

Let $\nu_x$ be uniform area probability on the ball of radius $h$ about $x/N$. Define
\[
 \mu_N=\frac{1}{N^2p_*}\sum_{x/N\in K}{\bf1}_{G_x}\nu_x .
\]
Its support lies in $K'=[-1/4,1/4]^2$. By \eqref{eq:one} its expected mass is bounded above and below by positive constants. Fix $0<t<2-b$. By \eqref{eq:two} and \eqref{eq:abundant}, for $d=\|x-y\|_\infty$,
\[
 p_*^{-2}\PP(G_x\cap G_y)\le C(h\vee(d/N))^{-b}.
\]
The mutual $t$-energy of $\nu_x,\nu_y$ is at most $C_t(h\vee(d/N))^{-t}$. For $d\ge4r$ this follows by separation. Otherwise rescale by $h$ and integrate $|z|^{-t}$ on a bounded disc, using $t<2$. Thus
\begin{equation}\label{eq:energy}
 \EE I_t(\mu_N)
 =\EE\iint |z-w|^{-t}\,d\mu_N(z)d\mu_N(w)
 \le \frac{C_t}{N^4}\sum_{x/N,y/N\in K}(h\vee(d/N))^{-b-t}
 \le C'_t.
\end{equation}
For each $x$, distances up to $r$ contribute $O(N^2 h^{2-b-t})$ to the sum and shells $d/N\asymp 2^j h$ contribute $O(N^2(2^j h)^{2-b-t})$. The latter sum to $O(N^2)$ since $b+t<2$.

Bounded diameter makes \eqref{eq:energy} a mass second-moment bound as well. Cauchy--Schwarz gives a fixed positive probability of mass at least half the mean. By Markov's inequality there are $m_0>0$, $B<\infty$ and $\delta>0$ independent of $N$ with
\[
 \PP\{\mu_N(K')\ge m_0,\ I_t(\mu_N)\le B\}\ge\delta .
\]
On this event normalize to a probability of energy at most $B/m_0^2$.

For a curve $\gamma$ and $u\ge0$ let $F_u(\gamma)\subset K'$ consist of points $z$ admitting times $v_1\le v_2\le v_3$ with
\[
 |\gamma(v_i)-z|\le u\quad (i=1,3),\qquad
 |\gamma(v_2)-z|\ge L/3.
\]
For large $N$ the whole support of $\mu_N$ lies in $F_{3h}(\eta_N)$, since $R/(2N)-h\ge L/3$. The incidence relation is closed jointly in $z,u,\gamma$ by compactness of the witness times as above.

Probabilities on $K'$ of energy at most $B/m_0^2$ form a weakly compact set by truncation of the energy kernel. Hence the event that $F_u(\gamma)$ supports such a probability is closed in the curve. Indeed, extract a weak limit of the witness measures and use the closed incidence relation on the curve-point product to retain full mass. For each fixed $u>0$ the closed-set inequality gives this event probability at least $\delta$ under $P$. The events decrease as $u\downarrow0$ and their intersection along $u=1/j$ is the event at zero by the same compactness.

Thus with probability at least $\delta$ a subset of $E(\gamma)$ supports a probability with finite $t$-energy. Its potential is finite almost everywhere for this measure, hence bounded by some $A$ on a subset of positive mass. Every ball of radius $v$ meeting that subset has mass at most $A(2v)^t$ by recentering on the subset. Summing over covers proves dimension at least $t$. This proves the test on letting $t\uparrow 2-b$.

For every $e_+<b<2$, \eqref{eq:abundant} holds for all admissible radii by the definition of $e_+$ and fixed-ratio positivity. Taking $r=r_0$ and then $b\downarrow e_+$ yields
\begin{equation}\label{eq:lower}
 d(P)\ge2-e_+ .
\end{equation}

\section{Choosing the outer radius}\label{sec:records}

\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
By \eqref{eq:upper} and \eqref{eq:lower} every $d(P)$ lies between $2-e_+$ and $2-e_-$. We now approach each endpoint by choosing the subsequence.

Fix $e_-<b'<b<2$. There are annuli of diverging ratio with $e(r,R)<b'$. Increase $r$ to $r_0$ if necessary and round the outer radius down to $2^n r$ using the updated $r$. By \eqref{eq:qm} and fixed-ratio bounds, $n\to\infty$ and $\arm(r,2^n r)\ge c\,2^{-nb'}$. Choose $k$ maximizing
\[
 W_i=2^{bi}\arm(r,2^i r),\qquad 0\le i\le n.
\]
Since $W_n\to\infty$, also $k\to\infty$. Replace the outer radius by $R=2^k r$. For each $0\le i\le k$ we have
\[
 \arm(2^i r,R)\ge c\frac{\arm(r,R)}{\arm(r,2^i r)}
 \ge c\,2^{-b(k-i)}.
\]
Rounding intermediate radii down gives \eqref{eq:abundant}. The constant is uniform because each comparison uses quasi-multiplicativity only a bounded number of times. Take $N=64R$. Along a further subsequence converging to some $P$ the energy test applies since $r/N\to0$. Thus $d(P)\ge2-b$. Let $b\downarrow e_-$.

For the other endpoint fix $0<b<b'<e_+$. Choose annuli of diverging ratio with $e(r,R)>b'$ and round the outer radius up to $2^n r$. Now $W_n\le C2^{-(b'-b)n}$. Choose $k$ minimizing $W_i$ on the same index range. On each bounded set of indices $W_i$ is bounded away from zero uniformly in $r$, so $k\to\infty$. For $R=2^k r$ we obtain
\[
 \arm(2^i r,R)\le C\frac{\arm(r,R)}{\arm(r,2^i r)}
 \le C\,2^{-b(k-i)},\qquad 0\le i\le k .
\]
Rounding intermediate radii up yields $\arm(s,R)\le C'(s/R)^b$ for $r\le s\le R$. This time choose $N=R$ and pass to a convergent subsequence. For each fixed small dyadic $h$, eventually $\lceil hN\rceil\ge r$. Hence the covering test gives $d(P)\le2-b$. Let $b\uparrow e_+$. If $e_+=0$ the universal bounds already agree. This proves both identities.
\end{proof}

\section{Consequences for the disc}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Under \eqref{eq:H} the family $\mathcal L$ consists of the single chordal law. In the upper half-plane from zero to infinity Miller and Wu \cite[Theorem 1.1]{mw} give almost sure dimension $D=2-a$ for the full double-point set. Their $\kappa'$ is our $\kappa$. The entire boundary trace has dimension $2-8/\kappa$ almost surely by \cite[Corollary 1.7]{mw}, crediting Alberts and Sheffield. Since
\[
 D-(2-8/\kappa)=\frac{(\kappa-4)^2}{8\kappa}>0,
\]
the interior double points alone have dimension $D$. The capacity parametrization has no constant intervals, since these could not increase hull capacity. A conformal map to the disc is locally bi-Lipschitz in the interior and so preserves this dimension by countable exhaustion. Hence $d(P)=D$, and Theorem~\ref{thm:criterion} gives $e_-=e_+=a$. This proves \eqref{eq:main}.

Let $p(h)$ denote the traversal probability in Theorem~\ref{thm:main}. Applying the open-set inequality and Lemma~\ref{lem:crop} as in \eqref{eq:cover}, with outer threshold $\rho$, gives
\[
 p(h)\le C_\rho\liminf_N\arm(\lceil hN\rceil,N).
\]
For the other direction use \cite[Theorem 1]{attach} at $L'=4\rho$, $R=\lfloor L'N\rfloor$, $r=\lfloor hN/4\rfloor$. For small fixed $h$ and then large $N$, with probability at least $c_\rho\arm(r,R)$ the discrete curve makes four traversals with weak inequalities at $h/2$ and $3\rho/2$. This event is closed by compactness of the ordered witness times. Disjoint interval interiors persist, and the separated radii prevent collapse. The event implies the desired strict traversals. Consequently
\[
 p(h)\ge c_\rho\limsup_N\arm(\lfloor hN/4\rfloor,\lfloor4\rho N\rfloor).
\]
For each fixed exponent error the two power bounds of \eqref{eq:main} apply once $h$ is small enough, uniformly for large $N$. Taking logarithms proves the assertion.
\end{proof}

\begin{corollary}
Assume \eqref{eq:H}. In the unit disc with four separated marks and alternating wired and free arcs, let $\alpha$ be a pairing of the two medial strands whose probability stays bounded below as $N\to\infty$. For $0<\epsilon<a$ and all sufficiently small $h$,
\[
 \limsup_{N\to\infty}
 \PP\{\text{both strands meet }\overline B(0,h)\mid\alpha\}
 \le C_{\epsilon,\alpha}h^{a-\epsilon}.
\]
\end{corollary}

\begin{proof}
Each strand has both endpoints outside radius $1/8$. The two hits give four traversals in total between radii $2h$ and $1/8$. Drop the conditioning at the cost of the reciprocal pairing probability. Lemma~\ref{lem:crop} and bulk comparison give the upper bound $C_\alpha\arm(\lceil hN\rceil,N)$. Apply \eqref{eq:main}.
\end{proof}

In the usual nondegenerate quad with opposite arcs wired separately, the two pairing events correspond to an actual primal crossing and its dual alternative. Their lower bounds follow from \cite[Theorem 1.2]{dmt} and duality for bounded extremal distances in both directions. Joining the wires changes relative weights by at most a factor $q$. The corollary leaves open a matching lower estimate for each pairing.

\paragraph{AI assistance.}
AI tools were used in developing the argument, checking the proofs and preparing the text.

\end{document}